\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,graphicx}
\usepackage[margin=1.05in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174965}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\usepackage{fancyhdr}
\newtheorem{thm}{Theorem}[section]\newtheorem{lem}[thm]{Lemma}\newtheorem{prop}[thm]{Proposition}
\newcommand{\B}{\mathbb B}\newcommand{\R}{\mathbb R}\newcommand{\W}{\mathcal W}\newcommand{\M}{\mathcal M}
\newcommand{\co}{\operatorname{conv}}\newcommand{\dd}{\,d}
\allowdisplaybreaks\emergencystretch=2em
\begin{document}
\begin{center}
{\small\color{ink} CONVEX GEOMETRY \quad / \quad MSC 52A10, 52A27, 52A40}\\[16pt]
{\LARGE\bfseries Adaptive witnesses, stability and quantitative\\[4pt] approximation in Moser's worm problem}\\[14pt]
{\large wearewell124578}\\[4pt]
28 December 2026 \quad$\cdot$\quad CC BY 4.0
\end{center}
\begin{abstract}
How much area can one force by choosing the next unit arc after seeing the positions of the preceding arcs? For the minimum universal area $\alpha$ and the guaranteed hull area $V_n$ after $n$ rounds, we prove
$\limsup n^2(\alpha-V_n)\le(9/2)\sup_{K\in\M}\Omega(K)^3$,
where $\M$ is the set of minimizers and $\Omega$ denotes affine perimeter. The estimate rests on an illumination-body inequality uniform along moving sequences of convex bodies. Polygonal stability gives faster rates. In contrast, if a fixed finite family of arbitrary rectifiable paths determines the minimum exactly, every strictly convex open arc of every minimizer is piecewise circular, with an additional isolated tangency to a straight side. We give quantitative localization by exposed points, an exact four-path example whose minimizer cannot be completed at low cost, and computer-assisted bounds
$.242100<\alpha<.24365393682186345968$.
We allow reflections. The geometric approximation and rigidity arguments are independent of the numerical certificates.
\end{abstract}
\setcounter{tocdepth}{1}\tableofcontents
\section{The order of the quantifiers}
Write $\W$ for the images of 1-Lipschitz maps $[0,1]\to\R^2$ starting at zero. This normalization includes all rectifiable paths of length at most one up to translation and reparametrization, including backtracking. A shorter path can also be extended by retracing. Motions include both components of the Euclidean group. A body is a compact convex set with interior. Put $P\vee Q=\co(P\cup Q)$, write $|P|$ for area, and let $\B$ be the unit disk. A body containing a congruent copy of each member of $\W$ is universal. Write $\alpha$ for the minimum area, $\alpha_k$ for the version with at most $k$ segments, and $a(\mathcal F)$ for the infimum for a fixed list. The last quantity is the infimum of the area of the joint hull of independently placed copies.

Two recurring tests are a unit segment $L$ and the two consecutive sides $T$ of an equilateral triangle of side $1/2$. Every direction has width at least $\sqrt3/4$ on $T$. Using the segment as base and the two extreme heights gives area at least $p_0=\sqrt3/8$. Using a diameter instead bounds the diameter by $8|K|/\sqrt3$. Thus after translation the bounded-area competitors are precompact. Universality is closed by compactness of placements for each path, so minimizers exist. Denote their family by $\M$, modulo translation where needed.

Keller \cite{Keller} used four fixed tests and a support-based covering argument. See also the nonagon of Choi \cite{Choi} and the earlier adaptive computations \cite{Earlier}. Here a challenger asks for $L,T$ first, then chooses each path after seeing all preceding copies. The respondent commits to a placement and cannot move it later. The challenger maximizes final hull area. Let $V_n$ be the supremum of the guaranteed payoff including the two initial rounds. Strategies need no measurability convention in this finite perfect-information game. Playing inside a minimizer gives $V_n\le\alpha$, and appending a fixed list gives $V_{m+2}\ge a(\mathcal F)$ for $m$ tests. The two protocols have different quantifiers even when the sets of allowed requests coincide.

\section{The cost of one more path}\label{cost}
Write $h_P$ for the support function, $S_P$ for length measure by outer normal, and $p=|P|$. We use $S_P=h_P''+h_P$ on the angle circle and mixed area $2V(P,Q)=\int h_Q\dd S_P$ \cite{Schneider}. For $s\ge0$ define
\[
 D_s(P)=\{x:|P\vee\{x\}|-p\le s\},\qquad
 q(P)=\max_{X\in\W}\min_g(|P\vee gX|-p).
\]
The extrema exist by Arzel\`a--Ascoli and continuity. A fixed disk in $P$ makes the cost coercive in the translation uniformly over normalized paths. Triangulating the visible edges, then approximating by polygons, gives
\[
 2(|P\vee\{x\}|-p)=\int(\langle u,x\rangle-h_P(u))_+\dd S_P(u).
\]
Thus $D_s$ is convex and compact. Each best placement lies pointwise in $D_{q(P)}(P)$, making this illumination body universal.

\begin{prop}[A support-function estimate for the whole request]\label{dual}
Put $D(P,Y)=\tfrac12\int(h_Y-h_P)_+\dd S_P$ and $d(P)=\max_X\min_gD(P,gX)$. Then
\[
 d(P)\le q(P)\le 2d(P)+d(P)^2/p.
\]
For a polygon with side lengths $l_i$ and unit normals $u_i$, the cost at a fixed orthogonal map $R$ satisfies
\[
 2\min_t D(P,RX+t)=
 \max_{\substack{0\le\lambda_i\le l_i\\\sum\lambda_i u_i=0}}
 \sum_i\lambda_i(h_{RX}(u_i)-h_P(u_i)).
\]
\end{prop}
\begin{proof}
For $Q=P\vee Y$, monotonicity and Minkowski's inequality give
$\sqrt{p|Q|}\le V(P,Q)=p+D(P,Y)\le |Q|$.
Rearrange and take extrema. The translation problem minimizes $\sum l_i s_i$ with $s_i\ge0$ and $s_i\ge h_{RX}(u_i)-h_P(u_i)+u_i\cdot t$. Linear programming duality gives the formula. Both linear constants are sharp for unrestricted compact additions $Y$: a single exterior point gives equality on the left, and $Y=(1+\epsilon)P$ about an interior origin gives equality on the right.
\end{proof}

\begin{lem}[Uniform disk comparison]\label{disk}
If $t-\arctan t=\pi s/p$, $t\ge0$, then $|D_s(P)|\le p(1+t^2)$, with equality for ellipses.
\end{lem}
\begin{proof}
For vertical Steiner symmetrization $S$ we have $S D_s(P)\subset D_s(SP)$. Indeed take the endpoints $x,y$ of a vertical section of $D_s$. The hulls $C=P\vee\{x\}, E=P\vee\{y\}$ have the same horizontal projection. The set of $(a,(b-c)/2)$ with $(a,b)\in C,(a,c)\in E$ is convex and has area $(|C|+|E|)/2$ by sections. It contains $SP$ and the upper endpoint of the symmetrized section. Interchange the two hulls for the other endpoint.

In a centered disk containing $P$, minimize polar moment among bodies of area $p$ whose illumination area is at least $|D_s(P)|$. This is a closed restriction by upper semicontinuity: along a convergent subsequence the positive-area limit supplies a common interior disk eventually, so the illumination bodies are uniformly bounded and every limit lies in the limiting illumination body. Symmetrizing about any central line preserves admissibility and strictly lowers moment unless already symmetric, by integration of squared distances on sections. The minimizer is a disk. For radius $r$, a point at distance $r\sec\theta$ adds $r^2(\tan\theta-\theta)$ by subtracting the circular sector from the tangent triangles. Set $t=\tan\theta$ and use affine covariance.
\end{proof}

\begin{thm}[Explicit rate]\label{rate}
If $j$ rounds guarantee area at least $a>0$, $a<\alpha$, then
\[
 0\le\alpha-V_{j+n}\le
 \left((\alpha-a)^{-1/2}+\frac{\sqrt a}{6\pi\alpha}n\right)^{-2}.
\]
One can always use $(j,a)=(2,p_0)$. The numerical certificate below permits $(9,.242100)$ and gives the strict upper estimate $(25.318+.10713n)^{-2}$.
\end{thm}
\begin{proof}
For $p<\alpha$ use Lemma~\ref{disk} and universality at budget $q(P)$ to obtain, with $t_0=\sqrt{(\alpha-p)/p}$,
\[
 q(P)\ge(p/\pi)(t_0-\arctan t_0)
 \ge\frac{\sqrt p}{3\pi\alpha}(\alpha-p)^{3/2}.
\]
Integrate $x^2/(1+x^2)$ with the denominator bounded by $1+t_0^2$. Ask for a maximizer. Until the target is crossed, the inverse square root of the gap increases by at least $\sqrt p/(6\pi\alpha)$ by convexity. Sum. If only a fraction $\lambda\in(0,1)$ of the maximum is attained, multiply the increment by $\lambda$. Polygonal requests suffice for this version by uniform approximation.
\end{proof}
\subsection{Completion with a prescribed core}
There is a useful extension in which the target is unknown even when $\alpha$ is known. Fix a body $A$ and put
\[
 b(A)=\min\{|K|:K\supset A,\ K\text{ universal}\}.
\]
The constraint is closed, and a disk in $A$ bounds the diameters of bounded-area extensions. Start with $W_0(A)=|A|$ and put
$W_{n+1}(A)=\sup_X\inf_g W_n(A\vee gX)$.
Then
\[
 0\le b(A)-W_n(A)\le
 \left((b(A)-|A|)^{-1/2}+
 \frac{n\sqrt{|A|}}{6\pi b(A)}\right)^{-2},
\]
with zero error if $A$ is universal. Indeed every subsequent illumination body at the worst-request budget contains $A$, so the same proof applies verbatim with target $b(A)$. In particular $W_n$ increases to $b$ uniformly when $|A|$ is bounded below away from zero and $b(A)$ is bounded above. The one-step cost is $W_1(A)-|A|$. This separates the price of an irreversible early placement from the unconstrained minimum.

\section{Moving illumination bodies and the speed of play}
Write $S_K=f\dd\theta+S_K^s$ and $\Omega(K)=\int f^{2/3}\dd\theta$. The fixed-body illumination formula is due to Werner \cite{Werner}. The body itself changes in the game. We need a one-sided estimate along arbitrary convergent sequences.

\begin{thm}\label{moving}
For $P_j\to K$ in Hausdorff distance, with $K$ a body, and $s_j\to0^+$,
\[
 \limsup_j\frac{|D_{s_j}(P_j)|-|P_j|}{s_j^{2/3}}
 \le \tfrac12 3^{2/3}\Omega(K).
\]
The coefficient is attained for a constant sequence of disks. Consequently
\[
 \limsup_n n^2(\alpha-V_n)\le\tfrac92\sup_{K\in\M}\Omega(K)^3.
\]
\end{thm}
\begin{proof}
Write $D=D_s(P)$ with $3s\le p$. Adjoining $r$ points of $D$ increases area by at most $2rs+(rs)^2/p$, by Proposition~\ref{dual} and subadditivity of the positive maximum. Thus a cap of $D$ beyond any supporting line of $P$ has area at most $36s$: every inscribed triangle costs at most $9s$, and the rectangle on a diameter with the two extreme heights has area at most four times the maximum triangle area.

Divide the normal circle into $k\ge3$ equal intervals of length $\ell$, avoiding atoms at endpoints. Remove the $k$ caps just estimated. For an interval $I$, put $L=S_P(I)$ and let $A,B$ be the endpoint contacts, $C$ the intersection of the two tangents. Any remaining point violating an intermediate support lies in $ACB$. Indeed the normal is a positive combination of the two end normals, and beyond the chord away from $C$ its projection is bounded by that of a point on the chord. Coincident contacts give no contribution. Projecting the two directed tangent segments on the middle tangent gives $|AC|+|CB|\le 2L$, hence triangle area at most $L^2/2$.

Make a closed chain of $k$ copies of the intervening boundary arc, rotating by $\ell$ at each step and matching endpoints. The chord vectors sum to zero and the tangents turn monotonically through one turn, so this bounds a convex body $P_I$ if $L>0$. Its area satisfies
\[
 \frac{k\cot(\pi/k)}4 L^2\cos^2(\pi/k)\le p_I\le\frac{k^2L^2}{4\pi}
\]
by the regular chord polygon and isoperimetry. In directions outside $I$ the projection of $C$ is at most the larger endpoint projection. Consequently the copied violating region violates supports only on its own copy of $I$. There the support and length element agree in the copied coordinates. The point formula puts all copies in $D_s(P_I)$, disjoint outside $P_I$. Thus the contribution is at most $(|D_s(P_I)|-p_I)/k$.

For $L<10\sqrt{s}/k$ use $50s/k^2$. Otherwise $p_I\ge s$ by the lower estimate (use $\cot(\pi/k)/k\ge1/(3\sqrt3)$). For $u=t-\arctan t\le\pi$, $t<5$ and
\[
 t^3-3u=3\int_0^t\frac{x^4}{1+x^2}\dd x\le3t^2u,\qquad
 t^2-(3u)^{2/3}\le(t^3-3u)/t\le15u .
\]
Here the middle inequality follows by factoring the difference of cubes. Lemma~\ref{disk} with $u=\pi s/p_I$ therefore yields
\[
 |D|-p\le \tfrac12 3^{2/3}s^{2/3}
 \sum_I\ell^{1/3}S_P(I)^{2/3}+52ks.
\]
Indeed the per-interval linear error is at most $15\pi s/k$, also covering the small-$L$ case.

Avoid atoms of all measures simultaneously. Take the upper limit first for fixed $k$ by weak convergence of length measures, then let $k\to\infty$. The absolutely continuous part converges by $L^1$ approximation by continuous functions and H\"older's inequality. For the singular part cover all but arbitrarily small mass by a compact null set. The intervals meeting it have total length tending to zero, and the sum on any subcollection is at most its total length to the power $1/3$ times its total mass to the power $2/3$. Subadditivity completes the limit. The disk computation gives equality asymptotically.

Put $C=3^{2/3}\sup_\M\Omega/2$. For every $\epsilon>0$, all positions with $L,T$ and $p$ sufficiently close to $\alpha$ from below satisfy $\alpha-p\le(C+\epsilon)q(P)^{2/3}$. Otherwise $q(P)\to0$ on a violating sequence. Fix $L$ and take a convergent subsequence by the diameter bound. The illumination bodies converge to the same limit by the single-point formula and a common interior disk. They are universal, hence the limit belongs to $\M$, contradicting the first assertion. Theorem~\ref{rate} gives uniform entry into this range. Each subsequent inverse square root increment is at least $1/(2(C+\epsilon)^{3/2})$. Let $\epsilon\downarrow0$.
\end{proof}

\begin{thm}[Finite budget and stability]\label{budget}
Let $E_m(D)$ be the least area missed by an inscribed polygon with at most $m\ge3$ vertices. If $0<ms\le p$, then
\[
 |D_s(P)|-p\le 51ms+(3\pi ms)^{2/3}E_m(D_s(P))^{1/3}.
\]
If some fixed $m$ and $0<\beta\le1$ give
$E_m(D)\le C(|D|-\alpha)^\beta$ for all sufficiently near-minimal universal $D$, then
\[
 \alpha-V_n=
 \begin{cases}O(n^{-2/(1-\beta)})&\beta<1,\\
 O(e^{-cn})\quad(c>0)&\beta=1.
 \end{cases}
\]
\end{thm}
\begin{proof}
Take a maximum inscribed polygon with vertices on the boundary by compactness and moving vertices outwards. Its portion outside $P$ costs at most $3ms$ by the point estimate above. The remaining chord caps $H_i$ have disjoint interiors and total area $E_m$. Write $d_i=|H_i|$, $p_i=|H_i\cap P|$. Any triangle in a cap has area at most $p_i+9s$, so $d_i\le4(p_i+9s)$. If $p_i<s$, use $40s$. Otherwise $H_i\subset D_s(H_i\cap P)$ since the added portion stays in the cap and outside $P$. The preceding scalar inequality gives $d_i-p_i\le(3\pi s)^{2/3}d_i^{1/3}+15\pi s$. Summing gives the claim since $3+15\pi<51$.

Set $s=q(P)$, $g=\alpha-p$, $z=|D_s|-\alpha$. For small $s$ with $g>0$, Lemma~\ref{disk} permits the hypothesis. Maximizing $B(ms)^{2/3}z^{\beta/3}-z$ over $z\ge0$ gives $g=O(s^{2/(3-\beta)})$. Larger $s$ are harmless. Thus the gap drops by at least a constant times $g^{(3-\beta)/2}$. Apply convexity to $g^{-(1-\beta)/2}$ when $\beta<1$, or iterate a fixed contraction otherwise.
\end{proof}
In particular if all minimizers are polygons, Theorem~\ref{moving} gives $o(n^{-2})$ even without a common vertex bound. With a common bound and $|D|-\alpha\ge c\,d_H(D,\M)^r$, approximate the vertices of a closest minimizer by points of $D$. Their hull lies within the same distance of that minimizer, hence within twice that distance of $D$. Steiner's formula and bounded perimeters give $\beta=1/r$. Quadratic growth gives fourth-order convergence, linear growth exponential convergence. These are conditional implications.

\section{Can a finite list certify the minimum?}
A strictly convex open arc means a relatively open boundary interval containing no nontrivial segment. No differentiability is assumed.
\begin{thm}\label{rigid}
Suppose $a(\mathcal F)=\alpha$ for a list of $m$ arbitrary paths. On every $K\in\M$, each strictly convex open arc is a union of at most $2\binom m2+1$ circular pieces. For each boundary circle arc with center $o$ and radius $R$, there is a direction $n$ isolated in
\[
 B(o,R)=\{u\in S^1:h_K(u)=u\cdot o+R\}
\]
whose support face has positive length and contains $o+Rn$. Thus a strictly convex minimizer, or even one positive-curvature $C^2$ arc of nonconstant curvature, rules out every finite certificate.
\end{thm}
Fix $K$. For $H=\co X$ write $\mathcal G_X=\{g:gH\subset K\}$ and
$E_X=\partial K\cap\bigcap_{g\in\mathcal G_X}gH$.
Every choice of placements has joint hull $K$ by strict area monotonicity. Every extreme point belongs to some $E_X$, since otherwise one could choose all copies to miss it. If $E_X$ is nonempty the path is critical, meaning that it has no interior placement. It has length one, since otherwise it could be enlarged and then shrunk about an interior point of $K$.

\begin{lem}\label{truncate}
If the hull $H$ of a critical path has a strictly convex open boundary arc $J$, then $\mathcal G_X$ is uncountable.
\end{lem}
\begin{proof}
At any smooth $p\in J$ with unit normal $n$, cut $H$ by $n\cdot x\le n\cdot p-\epsilon$. Project the path metrically onto this half-plane. Its length decreases strictly: in arclength coordinates the removed normal velocity has positive absolute integral during the excursion to $p$. The two ends of the cut chord are extreme and lie on the path. The cap projects into the chord, since locally the boundary is a concave graph over the tangent and the vertical fibers extend below the cut for small $\epsilon$. All retained extreme points are still present. Thus the cut hull $H_\epsilon$ has a strict placement $g_\epsilon$ by universality and dilation. Along a subsequence $g_\epsilon\to g\in\mathcal G_X$. Restoring the deleted portion must violate strict inclusion, so $gp\in\partial K$.

First consider a circular $J$. For fixed $g$, possible $p$ lie on the relative boundary of the closed contact set on $J$. Indeed, at interior contact take two close fixed normals on opposite sides in the shared arc. The displaced circle center has displacement $d$ with strictly negative projection on both normals, since their support points persist after truncation. This holds for intermediate normals too. A failure on restoration would have limiting normal the unique normal at $gp$, hence eventually an intermediate one, impossible since the original arc supplies the corresponding circle supports in $K$. Countably many such boundaries cannot cover $J$ by Baire's theorem.

Now suppose placements are countable. Discard the countably many nonsmooth points (their normal cones have disjoint interiors) and all relative contact boundaries. At a remaining $p$ the limiting placement has contact on a neighborhood. With $J_0$ rotation through $\pi/2$, let
\[
 C_g=\{(b,\omega):u\cdot(b+\omega J_0z)\le0
 \text{ whenever }z\in gH,\ u\cdot z=h_K(u),\ |u|=1\}.
\]
It has empty interior: an interior velocity is strictly inward at every contact, uniformly by compactness, giving strict placement by a small motion. Hence its linear span has dimension at most two and it has finitely many conic generators, including both signs for lines.

Normalize the translation and small angle of $g_\epsilon g^{-1}$ to unit joint norm and pass to a limit $v$. The displacement is nonzero because nearby contacts persist. Every fixed contact away from $gp$ survives truncation, and approximation by these contacts gives the remaining inequality at $gp$. Thus $v\in C_g$. On restoring the cap take a violating point and normal, subtract the feasible supporting inequality at $g$ and divide by displacement norm. In the limit the normal velocity at $gp$ is nonnegative, hence zero. Some nonzero generator used by $v$ is therefore tangent there.

For each placement and generator the set of contacts with zero velocity for some supporting normal is relatively closed by compactness. By Baire one such set contains a subarc. In arclength coordinates a constant tangent translation makes the perpendicular coordinate constant, and a rotational tangent field makes squared distance to its center constant, by absolute continuity. The first gives a segment, the second a circular subarc already excluded.
\end{proof}

\subsection{From common points to common circles}
Suppose $E_X$ contains a subarc of a strictly convex arc. Every placed hull has this boundary arc, since it contains the segment region between each closed subarc and its chord. Take distinct $g_j\to g_0$ by Lemma~\ref{truncate} and put $R_j=g_jg_0^{-1}$. For $p\in E_X$, both $R_jp$ and $R_j^{-1}p$ belong to $K$. A normalized limiting nonzero velocity therefore has zero component along every supporting normal at every such $p$. Translation is excluded by strict convexity. The center $o_X$ is determined by two nonparallel normal lines.

The interiors of the finite closed cover by the $E_X$ are jointly dense on the arc. The closed sets with nonempty relative interior still cover it. Remove their centers and all intersections with lines joining distinct centers. Each line cuts the arc at most twice. On each remaining interval the closed pieces grouped by center are disjoint, since simultaneous centers must lie on a common normal. Connectedness gives a single center, hence a circular piece. A corner would have to equal every applicable center, impossible by approach along an adjacent positive-radius piece and closedness (pass to one of finitely many covering sets). Consequently removal of the centers was unnecessary. This proves the piece count. Continuous positive curvature can take only one of the finitely many values on a connected arc.

\subsection{A translation obtained from truncations}
Inside a given circular arc shorten the interval successively for each witness. Either all its placements cover the current arc, or fix a placement missing a point and shrink to a neighborhood missed by that placement. Choose a closed subarc $I$ of angular length $0<w<\pi$ strictly inside the resulting interval. Let $\mathcal D$ be the nonempty set of common witnesses. Fix the other placements as just chosen.

For $X\in\mathcal D$, group its legal placements by orientation parity and $c=g^{-1}o$. There are only finitely many possible centers: each accounts for arc length $Rw$ on $\partial H$ and distinct circles intersect in at most two points. Each group is a compact set of angles. Fix an open preimage arc $J$ with center $c_0$. Apply the truncation argument there. We give the generic-point details because uncountably many angles alone need not contain an interval.

For each group discard the endpoints of complementary angle intervals, including isolated placements. These are countably many placements and each contributes only a nowhere dense contact boundary on $J$ by the circular argument. At every remaining limit from a group with $c\ne c_0$, two-sided legal rotations force zero normal velocity at $gp$. Hence $p,c,c_0$ are collinear, excluding at most two points per center. In groups with $c=c_0$, the contact normal $n$ at $gp$ must be an endpoint of a complementary interval of $B(o,R)$. Otherwise choose normals from that set arbitrarily close on both sides, within the placed arc, and repeat the displaced-center contradiction. These candidate normals are countable.

Within each $c_0$ group discard the boundary of the legal angle set. Also take countable bases of closed neighborhoods in $H$ and $S^1$. For each pair $P,N$ discard the boundary of the compact set of legal angles admitting a contact $(y,u)\in P\times N$, that is $u\cdot gy=h_K(u)$. For fixed $n$ and parity the map from angle to $p=g^{-1}(o+Rn)$ is a circle isometry in angular coordinates. Thus all these exclusions together are meagre on $J$. Choose a point outside them. In particular a whole interval of rotations about $o$ is legal.

Let $g_j$ be strict placements of the truncations tending to $g$. Adjust by translation to $\bar g_j$ mapping $c_0$ exactly to $o$. These are eventually legal. Each contact pair at $g$ is a limit of contact pairs at $\bar g_j$, by the neighborhood exclusions and a diagonal choice. Write $g_j=\bar g_j+d_j$. Contacts with $y\ne p$ persist in the sense that their approximating points survive truncation, giving strictly negative projections of $d_j$ on the approximating normals. Such contacts exist on $I$, so $d_j\ne0$. Pass to $d_j/|d_j|\to v_X$. Every contact normal has nonpositive projection on $v_X$ except possibly $n$. A positive exception must be isolated in $B(o,R)$ since adjacent equality directions near $n$ also give contacts on $gJ$.

\subsection{Area forces a side}
Use the resulting placements and velocities, zero on the other witnesses. Their translated joint hull $K_t$ has area at least $|K|$ even if it ceases to be universal. Put
\[
 b(u)=\max_{X:\ h_{g_XH_X}(u)=h_K(u)}u\cdot v_X.
\]
The support difference quotients decrease to $b$ as $t\downarrow0$, being quotients for a finite maximum of affine functions. Integrate against $(S_K+S_{K_t})/2$ using mixed area symmetry. Bound first by a fixed larger-step continuous quotient, use weak convergence and then dominated convergence. This gives
\[
 0\le\limsup_{t\downarrow0}(|K_t|-|K|)/t\le\int b\dd S_K.
\]
On $I$ only common witnesses touch and no isolated exception occurs. At angle $s$ from its left endpoint a unit vector nonpositive on the whole interval has projection at most $-\sin\min(s,w-s)$. Since $\dd S_K=R\dd s$ there, the distinct positive exceptions $N$ satisfy
\[
 |N|\le m,\qquad \sum_{n\in N} S_K\{n\}\ge2R(1-\cos(w/2))>0.
\]
An atom is precisely a straight side of that length and the exceptional contact is $o+Rn$. This proves Theorem~\ref{rigid}. Here $w$ refers to the shortened arc. Finally $a$ is upper semicontinuous in the paths as an infimum of continuous placed areas. On the compact space $\W^m$, absence of exact certificates therefore gives a strictly positive gap for each fixed $m$.

\section{Localization by points and by forced paths}\label{loc}
Let $P\subset K$, $\delta=|K|-|P|$, $f=h_K-h_P$ and $\mu=f(S_P+S_K)/2$ of mass $\delta$. After adjoining points to form $H\subset K$, put $g=h_K-h_H$. On an angle interval $I=(a,b)$ of length $\ell<\pi$ with $g(a)=g(b)=0$, one has
\begin{equation}\label{arc}
 \max_I g^2\cot(\ell/2)\le\tfrac12\int_I g\dd(S_H+S_K)
 \le\mu(I)+\tfrac12(f(a)g'(a+)-f(b)g'(b-)).
\end{equation}
Indeed $\int_I(g'^2-g^2)=\int_I g\dd(S_H-S_K)$. The minimum energy with a prescribed peak $u$ at $a+t$ is attained by sine interpolation on the two pieces, by the zero-endpoint Wirtinger inequality. Its value is $u^2(\cot t+\cot(\ell-t))\ge2u^2\cot(\ell/2)$. For the other inequality integrate by parts with $w=f-g\ge0$:
\[
 2\mu(I)-\int_I g\dd(S_H+S_K)=\int_I w\dd(S_P+S_H)
 +f(b)g'(b-)-f(a)g'(a+).
\]
These identities use the inner one-sided traces of the derivatives of support functions.

\begin{thm}\label{points}
With $m\ge3$ additional boundary points one can attain
\[
 d_H(H,K)\le\sqrt{\delta\tan(\pi/m)/m}.
\]
The best uniform coefficient of $\sqrt\delta$ is asymptotic to $\sqrt\pi/m$. If points must be exposed, the sharp asymptotic coefficient is $\sqrt{4\pi/3}/m$ on each class with diameter to inradius ratio bounded by a fixed $b>2$.
\end{thm}
\begin{proof}
For strictly convex $K$ divide the circle using $\nu=\mu+\epsilon\dd\theta$ of mass $B_0$. End each interval when its mass reaches $q^2\cot(\ell/2)$, splitting atoms as needed, where $q^2=B_0\tan(\pi/m)/m$. Each length is below $\pi$. If $m$ complete intervals ended before one turn, Jensen's inequality for the decreasing convex cotangent on $(0,\pi/2)$ would require more than $B_0$. Shorten the last interval if necessary. At the division normals add the unique support points, so both derivative traces of $g$ vanish there. Apply \eqref{arc} and pass to a limit. Approximate a general $K$ from outside by strictly convex bodies, replacing each half-plane of a circumscribed polygon by a sufficiently large disk allowing arbitrarily small outward error on the bounded region. Pass to convergent subsequences of points and normals. For sharpness truncate disjoint small caps of common depth $h$ at the vertices of a regular $(m+1)$-gon. One open cap is missed, at cost $h$ in support and total area loss $(m+1)h^2\cot(\pi/(m+1))$.

Here is the exposed version with explicit constants. For diameter $d$, inradius $r$ and perimeter $L_K$, set $B\ge d/r-2$, $T_0\ge L_K/r-2\pi$ and
\[
 C_m=\min_{0\le s\le2\pi}
 \left(\frac{3m^2}{4(\pi-s/8)}-\pi-\tfrac12\min(Bs,T_0)\right).
\]
We claim error strictly below $q$ if $0<q<r$ and $\delta<C_m q^2$. First let $K$ be polygonal. For every normal with $f\ge q$, the vertices in its open cap of depth $q$ form a circular interval. If $m$ vertices do not suffice, there are $m$ pairwise disjoint such vertex sets. Indeed choose one vertex, discard intervals containing it, and greedily stab the remaining linear intervals at earliest right endpoints. At least $m$ stabs remain and their triggering intervals are disjoint.

With incenter zero enlarge $P$ to $P\vee(1-q/r)K$. All selected support deficits remain at least $q$; update $f,\delta$ accordingly. Set $\phi=\min(f,q)$ and $s=|\{f>q\}|$ in angle measure. Since $f\le qh_K/r$, $r\le h_K\le d-r$ and $\int h_K=L_K$,
\[
 2\delta\ge2\int\phi\dd S_K+\int\phi'^2\dd\theta-\int\phi f\dd\theta,\quad
 \int\phi f\dd\theta\le q^2(2\pi+\min(Bs,T_0)).
\]
The first bound uses integration by parts and $\phi'f'=\phi'^2$ almost everywhere.

Between each pair of consecutive selected normals split at the normal of the first boundary edge exiting the first vertex set towards the next. Read the two portions from their respective selected normals, including the splitting edge in both. Its initial vertex is unavailable to the next cap. Thus in each of $2m$ portions of length $\ell$ the projection drops at least $q$, giving $q\le\int_{(0,\ell]}\sin t\dd S_K(t)\le\ell S_K((0,\ell])$ in local coordinates. Each edge is counted at most twice. Write $zq=\min\phi$ on the portion and $a$ for the length where $f>q$. The length measure and derivative terms together contribute, in units of $q^2$, at least
\[
 \frac z\ell+\frac{(1-z)^2}{\ell-a}\ge\frac{3+a/\ell}{4\ell}
 \ge\frac3{4(\ell-a/4)}.
\]
Use Cauchy--Schwarz on the descent, with $z=1$ if $a=\ell$. Summing by Cauchy--Schwarz gives $\delta\ge C_m q^2$, a contradiction. Approximate $K$ by inscribed polygons of exposed points in dense unique-support directions, intersect $P$ with them and first reduce $q$ slightly. The intersections converge to $P$ by shrinking about an interior point.

Now $C_m=3m^2/(4\pi)+O_b(1)$ by $L_K\le\pi d$, and $q<r$ is available uniformly for large $m$. For the reverse inequality let $N=m+1\ge5$, $\gamma=\pi/N$, and take the regular unit-circumradius $N$-gon. Cut each vertex on the chord joining its two neighbors. The remaining polygon has inradius $\cos 2\gamma$, so $\delta=N\tan\gamma(\cos^2\gamma-\cos^2 2\gamma)$. Missing a vertex costs at least $1-\cos2\gamma$ in its radial direction. Taking the limit proves sharpness.
\end{proof}

Without any initial $P$, the same disjoint-cap proof gives infimal error at most $\pi L_K/m^2$ using exposed points: sum $2L_K\ge q\sum1/\ell\ge2m^2q/\pi$. On an inclusion-minimal universal $K$, each exposed point can be forced to arbitrary precision by a polygonal request. Remove a small open exposing cap. A path missing from the remainder has some inscribed polygonal approximation also missing, by compactness of motions. Every placement inside $K$ must then visit the cap.

\subsection{Numerical consequences and their quantifiers}
Use the numerical lemmas below. For a four-segment universal body of area at most $.243660$ we have $1\le d<1.024$ and minimum width at least $w=.438207$. Then $r>.1788$, $L_K<2.63$. Indeed two or three incircle contact normals balance by separation and Carath\'eodory. Opposite contacts give $2r\ge w$. Otherwise their triangle has longest side $c\ge1$, altitude $h\ge w$ and $t=h/c\le\sqrt3/2$. At fixed altitude the perimeter is convex in the foot coordinate, maximized when a second side has length $c$. Thus $r\ge h/(2+e(t))\ge w/(2+e(w))$, $e(t)=2\sin(\arcsin(t)/2)$, using monotonicity of $t/(2+e(t))$. On either side of a diameter an arc enclosing area $a$ has length at most $u+\sqrt{d^2+u^2}$ with $u=2a/d$: decompose its concave polygonal graph into a convex combination of tents of equal height $u$ using slope drops, then use convexity of length and move peaks to endpoints. Pass to the limit and combine sides by convexity to get $L_K\le d+v+\sqrt{d^2+v^2}$, $v=2|K|/d$.

\begin{center}
\begin{tabular}{@{}lrrr@{}}\toprule
Initial copies & Remaining area below & Extra points & Error below\\\midrule
Four fixed & .005810 & 7 & .019993\\
Four fixed & .005810 &14 & .009733\\
Nine adaptive & .001560 &8 & .008988\\
Nine adaptive & .001560 &20 & .003515\\\bottomrule
\end{tabular}
\end{center}
Here the first two rows use the four tests below in a four-segment universal body. The others require 109-segment universality. The marked points are freely chosen. For an inclusion-minimal universal body ten further polygonal requests after the nine suffice for error $<.009094$, by $C_{10}$ with $B=3.74,T_0=8.45$. The latter requests may depend on the body and the history. All their placements work. Alternatively 29 requests chosen knowing only the body give error $<.009825$ by the perimeter estimate. Both assertions apply to every minimizer.

A finite menu of such 29-lists works for all sufficiently near-optimal universal bodies. Indeed the strict all-placement property persists locally by compactness, and a finite subcover of minimizers covers all sufficiently near-minimal competitors by subsequence compactness. There is also a single finite list from which 19 copies may be selected \emph{after} placement for error $<.009094$ for all bodies containing that list with area at most $\alpha+\eta$ for some $\eta>0$. Otherwise take increasing prefixes of a countable dense polygonal list starting with $L,T$, violating placements and $\eta\downarrow0$. A diagonal limit gives a minimizer and a simultaneous placement record with no successful 19-subset. Assign to each remaining real path a limiting copy along approximants. Every finite selection still fails by closedness, contrary to the adaptive result against this record.

\section{A stable pentagon that cannot be completed}
Use the point labels in the following table, with $r=\sqrt3/12$. The order in a row is the walking order.
\[
\begin{array}{ccl}
 L&0,1&(-1/2,0),(1/2,0)\\
 T&2,3,4&(-1/4,-r),(1/4,-r),(0,2r)\\
 U&5,\ldots,8&(-u,w),(-v,-w),(v,-w),(u,w)\\
 Z&9,\ldots,12&(-D,0),(-E,-G),(E,G),(D,0)
\end{array}
\]
Here $2^{44}(u,v,w)=(3636070985601,2867526324953,2939270410236)$ and
$2^{44}(D,E,G)=(7696581393662,6734508719455,1606570393813)$. Squaring the segment lengths verifies the length budgets. Keep $L$ fixed. Record the translation and angle (rotation first) of each remaining row as a vector $z\in\R^9$. By symmetry of the triangle hull and the axes take $\theta_T\in[0,\pi/6]$. Only $Z$ needs a second hand, obtained by reversing the vertical coordinate before rotation. Denote transformed points by $p_i$, their hull by $P(z)$ and signed triangle area by $[ijk]$.
\begin{thm}[Computer-assisted]\label{pentagon}
The four-test minimum, rounded down, is
\[
 a=.23770322674183733311134929206709942668\ldots
\]
The unique minimizing body up to motion is the pentagon $M$ with labels $0,10,7,1,4$. For any common container of area at most $.237704$, normalization by any placement gives $d_H(K,M)\le4000(|K|-a)$.
Yet every four-segment universal body of area at most $.243660$ satisfies $|P(z)|>.237850$ for every placement, and contains no copy of $.995001M$.
\end{thm}
\begin{proof}
Define $z_*$ in the first hand by
\[
 p_3=p_1,\quad p_5=p_4,\quad
 [10,2,7]=[4,6,0]=[4,9,0]=[1,11,4]=[7,12,1]=0.
\]
The three approximate parameter rows are\par\noindent $(.230167765,.102586053,.160290494)$,\par\noindent
$(.106982657,.133221529,-1.185349664)$ and\par\noindent $(.037788456,.026578883,-.070583970)$. Order the two horizontal equations first and then the two vertical ones, followed by the determinants. For this system $F$, the rational center $y$ and matrix $B$ in \texttt{Proof/exact.json} satisfy
$\|BF(y)\|_\infty<10^{-49}$ and $\|I-BF'\|_\infty<10^{-18}$ throughout the closed $10^{-48}$ box about $y$ (the second norm is induced). Thus $I-BF$ as a map of points is a contraction into that box and $B$ is invertible. Interval substitution gives the stated hull and area, edge lengths $>.15$, adjacent normal products $>-7/9$, and
$o+.13\B\subset M\subset o+.60\B$, $o=(.08,.1)$.

\begin{figure}[ht]
\centering\includegraphics[width=.88\linewidth]{pentagon.pdf}
\caption{The four paths in the minimizing pentagon. Labels 1 and 3 coincide, as do 4 and 5. Point 8 lies strictly inside.}
\end{figure}
The global check \texttt{Pent} below excludes the other hand and leaves only two boxes with $t=\|z-z_*\|_\infty<.00018$. To handle the coincidences consider the 512 signed polygon areas in the order
\[
 0,10,(2),7,(12),A,(11),B',(6),(9).
\]
Parentheses are optional independently. Choose one or both labels in either order from $(1,3)$ for $A$ and $(4,5)$ for $B'$. All areas agree at the root. For their gradients $G_j$ there,
$\max_j G_jv\ge .011\|v\|_\infty$.
Indeed for each coordinate $i$ and sign $\sigma$ the nine weighted rows in the data give a convex average $b$ satisfying $\sigma b_i-\sum_{k\ne i}|b_k|>.0110367$ by interval arithmetic (\texttt{PentCheck.py}). Use a largest coordinate of $v$.

It is important that an arbitrary row need not be ordered after perturbation. Maximize the linear part in the actual displacements $d_i$. Each old edge contributes half its length times the outward normal component of the sum of endpoint displacements. At a double point the two incident edges can choose their maximizing labels independently, preferring a common label in ties. If they choose $i,j$ respectively, $p_j-p_i$ lies in the positive cone of the incoming and outgoing tangents by the two normal comparisons. This orders the pair counterclockwise about $o$, since both tangent lines have clearance $.13$ before perturbation. For distinct original positions the consecutive radial determinants remain positive by interval substitution with coordinate errors $1.92t$. By continuity this gives one turn, hence disjoint fan interiors. The maximizing row therefore has area at most $|P(z)|$. Rotation radii are below $.501$, so $|d_i|\le1.92t$ and replacing velocities by displacements costs at most $.251t^2$ per point in norm. The quadratic determinant terms and linearization cost together are bounded by $(6(1.92)^2+12(.60)(.251))t^2<26t^2$. Consequently
\[
 |P(z)|\ge a+.011t-26t^2\ge a+.006t .
\]
Strict inclusion increases area, proving uniqueness.

The hull moves by at most $e=2t$. For $x\in K$ at distance $h>24t$ from $M$, choose the nearest edge at the projection, choosing the better aligned incident normal at a vertex. Its normal excess $k$ is at least $h/3$ by the normal products. For edge length $l$ the triangle to the perturbed endpoints has doubled area at least $lk-e(l+2h)-e^2>.7lk$. Scaling about $x$ by $(k-e)/(k+e)\ge3/5$ puts its interior beyond the perturbed hull. Thus $|K|-a>.006h$. The case $h\le24t$ gives the claimed constant directly. Small dilates show the exponent is sharp even after alignment, by diameter.

Finally \texttt{Prefix} excludes the small four-copy hull under the enlarged total budget (and gives $>.238500$ for the other hand). \texttt{Exile} excludes a fixed rational pentagon $M_0$ within $2\cdot10^{-11}$ of $.995M$. As $b+.19466\B\subset M$, $b=(.137046,.13717)$, we have $M_0\subset .995001(M-b)+.995b$. In fact some vertex of every copy of $M$ has distance $>.000973$ from $K$, since shrinking about the corresponding $b$ reduces every support by at least $.004999(.19466)>.000973$.
\end{proof}
\section{Certifying entire placement boxes}
Here is a useful way to avoid computing a separate maximizing path for every hull. For $H\subset P\subset J$ one has
\[
 q(H)-(|J|-|H|)\le q(P)\le q(J)+(|J|-|H|).
\]
Indeed $p+q(P)$ is monotone, even with the path fixed before minimizing. More precisely, for a polygon $H$ and one candidate $X$, subtract $|J|-|H|$ from the minimum over both hands and all angles of the dual value in Proposition~\ref{dual} divided by two. This gives a certified lower bound throughout the box. On an angle interval one can fix a feasible dual vector and a test point for each normal. The resulting lower function is a constant plus a sine and cosine, whose minimum is obtained at endpoints or a stationary point. Finite such subdivisions suffice for every strictly smaller bound by compactness. For $J=H+\epsilon\B$ the loss is $\epsilon\,\mathrm{per}(H)+\pi\epsilon^2$.

\subsection{Signed area and support rows}
Write $S=\sum\det(p_i,p_{i+1})$ on a cyclic list and $P$ for its hull. We require $S\le2|P|$. For at most five entries replace any nonextreme entry by a vertex maximizing the affine expression. Splitting at the repetition leaves a loop of length at most two with zero contribution and a shorter list. If all are extreme and there are at least four, slide a vertex parallel to the chord of its hull neighbors until extremality fails, choosing the end not decreasing $S$. Area stays fixed, and the interval is bounded since the remaining triangle has interior. This reduces to the preceding case and ultimately to triangles.

For longer lists it suffices that in some projection $x$, the cyclic differences $x_{i+1}-x_{i-1}$ change sign at most twice after zeros are removed. In fact if all vanish then $S=0$. Otherwise number the nonnegative block $1,\ldots,m$. By monotonicity on alternate indices a minimum occurs at 0 or 1 and a maximum at $m$ or $m+1$. On both chains from minimum to maximum the trapezoidal integral of $y$ has nonnegative vertex weights. Replace heights by the convex lower boundary. Each backward interval is contained in its preceding forward interval, whose chord dominates the shorter chord there. Thus each negative trapezoidal error is paid for by a distinct forward step. The lower integral bounds the sum from below, and negating heights gives the upper bound. The difference of the two sums is $\pm S/2$. Ordinary monotone chains also suffice. Ambiguous signs in the program are tested both ways.

For true counterclockwise edges $e$ from $p_e$ put $n_e=(e_y,-e_x)$ and $z_e=h_K(n_e)-n_e\cdot p_e$. When $P\subset K$, $\sum z_e=2V(P,K)-2|P|\le2|K|-2|P|$. Choose three verified edges $a=v-u,b=t-r,c=s-t$ with positive $A=\det(a,b),B=\det(c,a),C=\det(b,c)$. Set $L=|a|$, $\lambda=AB/(CL^2)$. For a test hull $X$ define
\[
 D_\lambda(X)=\max_y\{y-\min_X y+\lambda\ell_X(y)\},
\]
using nonempty horizontal sections of length $\ell_X(y)$. If every orientation gives at least $W$, then
\[
 z_a+(B/C)z_b+(A/C)z_c\ge LW-\det(a,t-u).
\]
Indeed the weighted normals sum to zero. Rotate $a$ to the right and divide by $L$. The first normal points down with unit length, the others have horizontal components $\lambda,-\lambda$ and vertical components summing to one. Evaluate at a lowest point and the two section endpoints. Subtract the old supports using $t$ on both lines. Multiply by $0<f\le1$ with $fB/C,fA/C\le1$. Spend the remaining coefficients on any lower estimates $z_e\ge\det(q_e-p_e,e)$ for already placed points $q_e$, or zero, and add $S$. This gives a lower bound for $2|K|$ without introducing placement parameters for $X$.

\subsection{An exact test for a box of projections}
Fix $a<b$, $x_i\in[a,b]$ and $\sum d_i=\sum x_i d_i=0$. Let $T_s$ be the piecewise affine tent of height one at $s$ and zero at the other endpoints, allowing a peak at either endpoint. Among bodies projecting over $[a,b]$ and points $(x_i,y_i)$ in them,
\[
 \sup\frac{\sum d_i y_i}{2|K|}
 =\max_{s\in\{a,b,x_1,\ldots,x_n\},\ \sigma=\pm1}
 \frac{\sum[\sigma d_i]_+ T_s(x_i)}{b-a}.
\]
Indeed trim to the strip and subtract the line joining a point on each end fiber. Neither operation lowers a nonnegative quotient. The upper and negated lower graphs are nonnegative and concave. Interpolate at the nodes to reduce their integrals, keeping the tested heights feasible. Each interpolant is a nonnegative sum of tents, by subtracting the endpoint values times endpoint tents and matching interior slope drops. Each tent has integral $(b-a)/2$. This proves the bound, and a single triangle attains it by choosing the peak-side boundary for $\sigma d_i>0$ and the base otherwise. Without the two balances translation or shear gives an unbounded quotient.

For $S$ take $d_i=x_{i-1}-x_{i+1}$. Allow independent intervals $[L_i,U_i]$ and let $s$ vary throughout $[a,b]$. At fixed $s$ the numerator is separately convex on each side of $s$ in each coordinate, since its own weight is independent of that coordinate and the other weights are positive parts of affine functions. It suffices to test endpoints and $s$ whenever admissible. Between consecutive interval endpoints all weight signs are fixed for each choice. Multiplying the difference from a proposed bound by $(s-a)(b-s)$ leaves a polynomial of degree at most three. Check its endpoint limits and stationary points, and evaluate the original expression at nodes. For $(6,3,2,0,7,[0,7])$ the endpoint values are $31/35,1$ but the sharp bound is $36/35$, attained at 2. Thus checking only box corners can be unsound. See \texttt{Proof/Projection.py}.

\subsection{The five-segment tests}
For $\lambda_0=j/10000$, $j=2700,2710,\ldots,3740$, set $S_0=1/\lambda_0$,
$c=(S_0^2-4)/(S_0^2+4)$, $s=4S_0/(S_0^2+4)$, $b=\arccos c$, $a=\arccos(c/2)$, $d=\csc a$. Start at $A=(-d/2,0)$, with $C=-A$. Follow the tangent at angle $a$ to $C+(-\sin a,\cos a)$, the unit arc about $C$ to angle $b$ in the same parametrization, then its tangent for $d/2$ to $(-w,Y)$, where $w=s-d(1+c)/2$, $Y=c+sd/2$. Join to $(w,Y)$ and finish by symmetry. Replace both arcs by their end tangents, enlarging the hull. The resulting length is $2(s+2\tan((a-b)/2))$. Put $g=d/2-w$. We have $Y+2\lambda_0w=1$.

Before normalization $D_{\lambda_0}\ge1$. Indeed \texttt{Bank.py} gives $p=2\arctan x\in(0,b)$ with $x<g$, $\tan((b-p)/2)<d/2$, $Y\cos p>(d-g)\sin p$ and
\[
 Y\cos p-g\sin p+\lambda_0 d/(1+(g/Y)\sin p)>1.
\]
Consider rotations $\theta,\pi+\theta$ for $0\le\theta\le\pi/2$ by symmetry. For $\theta\ge a$ use the endpoint separation. On $[b,a]$ use a vertical radius from $A$ to the reflected arc. On $[p,b]$ the shoulder separation from $A$ is at least $\cos(b-\theta)+(d/2)\sin(b-\theta)\ge1$. Below $p$ the section through the left shoulder reaches the opposite descending segment of the hull joining the right shoulder to $C$, giving at least $\cos\theta+g\sin\theta\ge1$. For the inverted orientation use the section from $C$ to the segment from $A$ to the left shoulder. Its length is $d/(\cos\theta+(g/Y)\sin\theta)$ and its height above the opposite shoulder is $Y\cos\theta-g\sin\theta$. The displayed test applies. Thus the rounded-down reciprocal length works for every $\lambda\ge\lambda_0$.

For box evaluation enclose edge differences by rectangles. If $\phi,\psi$ are the positive turns from $a$ to $b$ and $c$ to $a$, then $\lambda^{-1}=-\cot\phi-\cot\psi$. Maximize first over the largest angle of $b$ and smallest of $c$. In the remaining angle the second derivative is
$-2(\cot\phi+\cot\psi)(1+\cot^2\phi-\cot\phi\cot\psi+\cot^2\psi)>0$.
Thus corner directions suffice. Round $\lambda$ down to the table, using the width fallback below it. Bound $LW$ below by $\xi\cdot a$ with $|\xi|\le W$.

\subsection{Enumeration and the adaptive bound}
\begin{thm}[Computer-assisted]\label{nine}
Put $Q=2^{48}$ and $A_+=\lceil242100Q/500000\rceil/(2Q)$. Nine adaptive requests with at most 109 segments force area $>A_+>.242100$. In particular $\alpha\ge\alpha_{109}>.242100$.
\end{thm}
\begin{proof}
The executable finite enumeration is in \texttt{Short}. Its mathematical specification follows. The fifth kind of information, besides the initial four tests, is a chord in any prescribed direction of length $W=.438925$. A single placed 109-segment test supplies all of them. The file \texttt{Old/ShortWidth.py} checks length and width on the edge normals. Between switches a positive width has negative second derivative, so this suffices. The difference body contains $W\B$. Additional moving tests are symmetric three-segment paths of the two types above with coordinates on the $4/Q$ grid. Length, reflection or half-turn symmetry and either centered inradius $.11$ or endpoint distance $>.76$ are checked before use.

Normalize as in Theorem~\ref{pentagon} and set $Y=y_T$. Under the area cap vertical width is at most $2A_+$ and diameter $<1.11914$. The triangle width $(\sqrt3\cos\theta+\sin\theta)/4$ gives $\theta<.28$ and $|x_T|<.42$ by its horizontal extensions. Vertical extensions give $-.35<Y<.22$ and $-.21<y-Y<.341$ for every point. Disk centers have $|x|<.50914$ and relative height in $[-.11,.24]$. The long endpoint chord gives $|\theta_Z|\le.71$ modulo $\pi$ and $|x_Z|<.33$. Cover both hands. The original plan separates one reflected root and fourteen angle ranges for $U$ crossed with the sign of $x_T$, then subdivides. Of 86 jobs replace only $(9,28,14)$ by five. Their common angular range in grid units is $[-848647054782656,-848345474450388]$, covering subdivision 14 (zero-based) of $[-3.030000000001,-2.999999999999]$ into 28. Their abutting horizontal intervals cover $[-.51,.51]$. The replay reads back endpoints, thresholds and identities.

For a new test, enclose each old point relative to $Y$ in a rectangle. Intersect the four hulls formed by choosing the same corner type in every rectangle. This intersection is inside every possible hull, since each direction has one simultaneously minimizing corner type. Take a verified inner polygon $H$ there. For normals scaled by edge length and nonnegative weights $a_i$, a new copy $RX+t$ must satisfy
\[
 \sum a_i(n_i\cdot t+h_{RX}(n_i)-h_H(n_i))
 \le(2A_+-2|H|)\max a_i.
\]
Use balanced triples or pairs cancelling a coordinate. For each edge choose one test vertex throughout an angular window. The nonnegative part of the smaller endpoint projection bounds the support below since $0\in X$ and intermediate unit vectors are positive combinations with coefficient sum at least one on short arcs. Retain all surviving windows, merging outwards. The coarse grid is $2^{-20}$ with rectangle padding $1024/Q$ plus one coarse unit, projection deduction 16 coarse squared units (rotation error $104/Q$, normal coordinates below four in real units), and eight units of translation padding before snapping to multiples of four on the fine grid.

Within a box share translations and the variables $\sin\delta,1-\cos\delta$ for each body about its middle angle. For middle vector $v$ the rotated vector is $v+\sin\delta\,Jv-(1-\cos\delta)v$, with $J$ the quarter turn. In same-body determinants the quadratic rotation term is exactly $2(1-\cos\delta)\det(v_i,v_j)$. Bound remaining products by affine minorants, e.g. for $|x|,|y|\le1$ use $axy\ge-|a|\pm(|a|x+ay)$. A nonnegative combination strictly above budget on the whole box closes it, or on one slab deletes that slab. Otherwise add a test or bisect with shared endpoint. Floating point proposes choices. Integer checks validate the rows and deletions.

In units of $1/Q$, the half-angle Taylor and doubling enclosures allow 100 for rotation, 800 for the sum of coordinate coefficient errors and 6000 for projection signs. Coordinate coefficient absolute sums are below four. A weighted determinant thus costs at most 13400 including product truncations. The mixed rows have at most $8+3+24$ terms and ordinary ones at most 44. The deduction $4000000$ exceeds $3(44\cdot13400+4000)+2000$ after affine relaxation. For at most 25 weights the extra 1000 exceeds $25(1+27)$. Edge rectangles use $2^{-22}$ with two extra units and the three support coefficients are rounded outwards on $2^{-24}$.

\begin{center}\small
\begin{tabular}{lrrr}\toprule
Jobs&Nodes&Closed leaves&Area rows\\\midrule
85 retained&162865807&69615308&1387215363\\
5 replacements&1031472&450921&9966354\\
Total&163897279&70066229&1397181717\\\bottomrule
\end{tabular}
\end{center}
Follow the actual answers. Exiting a necessary box or failing a window test already certifies excess using the requests involved. For a positive combination at the actual parameters at least one row exceeds budget. Only then ask for its height test if needed. The retained jobs use at most eight moving requests including trials. The replacements have respective maxima $7,7,7,7,8$ for moving copies, and forbid mixed rows at eight. Width chords share one owner, counted when requested. The trial counts including $L$ are $8,8,8,8,9$ and the mixed rows need at most $8,9,9,9,8$ including $L$. Hence the bound holds along each play. Compactness for a minimizing container gives strictness for $\alpha_{109}$.
\end{proof}

The same enumeration rules apply to the three smaller checks in Theorem~\ref{pentagon}. For \texttt{Pent} use diameter $<1.09791$ and triangle angle $<.209$. For \texttt{Prefix} use diameter $<1.024$ and angle $<.324$. The diameter bound is the two-hand check \texttt{D243660} in \texttt{previous/From34}, starting with a diameter segment of variable length at least $1.024$ and the triangle width bound. The four-segment width test has successive points $(-a,d),(-b,c),0,(b,c),(a,d)$ with
$2^{44}(a,b,c,d)=(4091669396128,2841938283857,4199960543175,7709031464928)$ and width $>.438207$.
In both runs $|x_T|\le.385$, $-.22\le y-Y\le.35$. Only cycles entirely among the first 13 labels may use the smaller prefix cap. For \texttt{Exile} keep five initial points fixed. The horizontal span $>.99499$ gives $|x|<.527$ and vertical width $<.490$. The first moving center has height in $[-.15,.45]$, with subsequent relative heights in $[-.51,.51]$. The three checks use a row deduction of two million units for their shorter rows. The supplied driver also verifies the two stopping boxes after restoring the common vertical shift.

\section{Recovering the bound with shorter paths}
\begin{thm}
For the certified width rows $(k,w)$ of \texttt{ShortWidth.json}, $k\ge6$, one has
$\alpha_k>A_+-\frac38(W-w)_+$, $W=.438925$. In particular the strict lower bounds for $k=6,7,8,108$ are respectively $.242013646593$, $.242035715718$, $.242059185288$, $.242099999493$.
\end{thm}
\begin{proof}
Only width in Theorem~\ref{nine} needs repair. Assume $|K|\le.2422$ and some directions have width below $W$. Modulo $\pi$ these are within $.46$ of the normal of the unit segment and within $.025$ of a side normal of the triangle, hence in one interval of length $.05$. Use the successive width witnesses through row $k$. For minimum switch separation $g$ and consecutive actual switches separated by $G$, width at distance $t$ from the nearer switch is at least $w(\cos t+\tan(G/2)\sin t)$ by sine interpolation. For current interval length $D$ the script verifies
\[
 0<r<g/2,\quad D+2r<g,\quad w(1-r^2/2+(g/2)(r-r^3/6))>W .
\]
Thus retain a single $r$-neighborhood and update $D$ to $\min(D,2r)$. Make the last selected edge horizontal at zero with opposite vertex $V=(0,h)$. Put $h_0=.43869$, $b=.22r$, $R=wg/2-(W-w)/g$. The rational checks in \texttt{Slide.py} give
\[
 w>h_0,\quad r\le.009,\quad W\tan(r/2)<b\le.002,\quad R-b>100(W-w).
\]
If $h\ge W$, interpolate with endpoint values $W,w$. The sine coefficient $(w-W\cos G)/\sin G$ increases with $G$ and is at least $R$, contradicting deficient width. Thus $w\le h<W$, and the same computation on both sides gives $[-R,R]\times\{0\}\subset K$.

Write $\delta=W-h$, $\sigma=100\delta$. Adjoin either $P=(z,W)$ with $|z|\le\sigma$, or $[-b,b]\times\{-\delta\}$, taking convex hulls. Each repair gives width at least $W\cos t+b\sin t\ge W$ on the deficient interval. We prove one costs at most $3\delta/8$. Work with polygons by inner approximation retaining the finite witnesses and take limits using compactness of the choices. Suppose every cost is larger. Horizontal span is at most $2|K|/h_0<1.105$ by the vertical chord. Put $\epsilon=.01105$.

The lower repair lowers the graph by at most $\delta$ by vertical extrusion. Outside $[-b,b]$ each changed portion is a line to an old contact. The difference is convex there, bounded by the triangle of height $\delta$ vanishing at that contact. Write $-c,d$ for contact abscissae, using $-b,b$ on unchanged sides. Then $2b+(c+d-2b)/2>3/8$, so $l=c+d>.746$. The lines rise outward with slope at most $\delta/(R-b)<.01$ by the original base, with intercept at most zero. Thus the low chord endpoints have heights $p\le.01c$, $q\le.01d$.

Minimize the upper cost in $z$. Its double is $\sum(n_i\cdot P-h_i)_+$ for length-scaled normals. Choose subgradient weights one on visible edges, zero on hidden ones and fractions on tangent edges, so the summed normal $(J,s)$ has $Jz\le0$ and $J=0$ at an interior minimum. Taking proportional pieces of tangent edges gives contacts $(x_i,y_i)$ on either side of $z$ with $J=y_1-y_2$, $s=x_2-x_1$. Testing the supports at $V$ gives $.75\delta<Jz+s\delta\le s\delta$. At $z=\sigma$, $y_1\le y_2$ and the left tangent passes above $V$, so both heights exceed $W-\epsilon$. Reflect for the other endpoint. The two chord projections overlap since $s+l>1.105$. The signed quadrilateral area therefore gives $2|K|>(.75+.746)(W-2\epsilon)>.4844$.

At an interior minimum both heights equal $y<W$. Write $x_1=z-a$, $x_2=z+a'$, reflecting so $\theta=a/s\le1/2$. Set $m=(W-y)/a$, $n=(W-y)/a'$, $\lambda_0=(W-y)/s$. We claim
\[
 \lambda_0<.294+.01(1-2\theta)\mathbf1_{\{q\le0\}} .
\]
Choose upward direction proportional to $(t,1)$, $|t|\le.01$. A deficient normal gives height of $P$ above the minimum below $W+\delta+.024(.009)<.43943$. When $q>0$ instead use $t$ equal to minus the ascending slope of the new lower right segment. The height is at most $W+\delta+.01(.024+.002)<.43943$. If the claim fails then $m,n>.294$ and the tangent normals in these coordinates are proportional to $(-(m+t),1-mt)$ and $(n-t,1+nt)$. Scale to opposite horizontal components and vertical sum one. The common horizontal magnitude is
\[
 \frac{\lambda_0+t(2\theta-1)-t^2/(m+n)}{1+t^2}
 \ge\frac{.294-.01^2/(4\cdot.294)}{1+.01^2}>.293.
\]
Using both section endpoints now contradicts the five-segment bound $D_{.293}\ge.43946518$.

Hence $y>W-.304s>\epsilon$. The signed quadrilateral, adding the triangle above the upper chord when $h_0>y$, gives
\[
 2|K|\ge sh_0+ly-E,\qquad E=(a+d-z)p+(a'+c+z)q.
\]
For $q>0$, writing $M=\max(c,d)$ gives $E\le.01((s+.024)M+2M(l-M))\le.01(s+.024+2l)^2/8$. For $q\le0$ use $E\le.01(\theta s+l+.024)^2/4$. Substitution gives lower bounds $.485544105$ and $.4848853$ respectively. Both expressions increase in $s,l$ up to $1.105$ since the penalty derivatives are below $.02$ and $h_0-.304(1.105)>.02$. The second increases in $\theta$ by differentiation. Use $s=.75,l=.746,\theta=0$. This contradiction proves the repair estimate. All earlier placements survive it, so Theorem~\ref{nine}'s exclusion applies to the enlarged body.
\end{proof}
\section{A universal polygon with 49 sides}
\subsection{The certificate principle}
For a polygon with rows $(n_i,h_i)$ and no parallel pair, enumerate triples with positive cyclic determinants $a_i=\det(n_j,n_k)$. At orthogonal part $M$ the least homothety factor after translation is
\[
 F(M)=\max_T H_T(M),\qquad H_T(M)=
 \frac{\sum_{i\in T}a_i h_X(M^T n_i)}{\sum_{i\in T}a_i h_i}.
\]
This follows by eliminating translation by the planar half-plane theorem. The denominator is positive by evaluation at an interior point. Equality forces all three contacts and a unique translation. At fixed hand the left derivative of the maximum is the minimum of the active left derivatives. For a support term the left derivative is the least $\det(p,n_i)$ on the support segment in placed coordinates, attained at its counterclockwise end. The right derivative is at least the left one, since each ratio is a maximum of sinusoids with bounded second derivatives.

Here and below, a certificate of impossibility uses finitely many support labels. Choose extreme endpoints so that they belong to the path. The shortest open tour of distinct labeled points costs at most the path length. Uncrossing strictly crossing chords by reversing a subpath shows each prefix is a circular interval. Indeed a jump into the interior of the unvisited block would separate the remaining points on the two sides of a chord. Repeated labels can be inserted at zero cost in normal order growing from the visited side. Reversal and restriction to fewer labels preserve the interval property. One may fix all potential test choices on the original hull before choosing the tour.

Set a reference label to zero by translation, retaining its original position $C$ as a parameter. Nonnegative multipliers on contact, support comparison, containment, derivative and failed test inequalities give $\sum f_i\cdot p_i\ge b(C)$, with affine $b$. Reset the reference force to balance all forces. Telescoping along the tour yields the necessary inequality
\[
 \min_C b(C)\le \mathrm{length}(X)\max_I\Big|\sum_{i\in I} f_i\Big|.
\]
Use prefixes or their complements omitting the reference. A proposed order split is checked by growing circular intervals one end at a time from the empty set, respecting precedence, then retaining only those extendible to the full set by a reverse pass. Angles are represented by rational half-angle parameters. For affine interpolation of forces on a parameter box the norm upper bound is tested at corners by convexity, with any approximation errors charged to the right side of the linear inequality. This test involves no sampling of the space of paths.

\subsection{Constructing the 32-sided starting body}
Use the universal 27-gon $D_{19}$ of \cite{Earlier}, with rational rows reproduced in \texttt{From31/VerifyFull.py}. The supplemental checks include its covering certificates. Write $p_i=h_i-n_i\cdot x$, $\epsilon=.000110$, $u=.005p_7/\epsilon$, $v=(.995p_6+.005p_7)/\epsilon$. Thus $0\le u\le v$. Intersect $D_{19}$ with $v+tu\ge c$ for the following five pairs:
\[
\begin{array}{cc}
 -.5893361587799254&.4106638412200746\\
 0&.47924871961368453478968259\\
 1.6&.66451055658566\\
 1.6474&11121603964293/16600000000000\\
 4.92&1
\end{array}
\]
Call the result $D$. The point here is that the five inequalities hold in a \emph{common} placement.

We detail the intermediate computer lemma, since using only the area of the starting polygon would not justify the cuts. It suffices to cover polygonal paths by dense sampling and compactness. Put $G=D_{19}\cap\{v\ge1\}$. If the path does not fit $G$, maximize the attainable minimum of $v$ in $D_{19}$ by compactness, obtaining $r<1$. There is no strict placement at this cut. Choose an active triple of nonpositive left derivative. The front part of \texttt{Verify29.cjs} excludes all cases except $038$ with contacts on $8,0,3$ and the cut (label 11) visited in that order up to reversal. Indeed the new line must touch by maximality, and the triple and an additional support on the cut give the four labels of the test above. Call them $A,B,D',C$. Write $f(t)=\min_X(v+tu)$ in this placement. It is nondecreasing and concave. The eight tables of \texttt{proof/Check.py} give the following alternatives:
\begin{enumerate}
\item $f(-.589)>.411$ and $f(4.4)>1$.
\item At three test angles of hands $+,-,-$, the pairs of ratios $(038,018),(038,018),(038,038)$ are all at least one. The third pair has separate supports on 8, one visited no earlier than $D'$ and one no later than $B$. A support minimizing $v+tu$ may be taken no earlier than $D'$ for $-.61\le t\le5$. The doubled half-angle tangents relative to the model at zero below have absolute bounds $.0035,.0035,.0024$.
\item At $-.589,0,1.6,4.92$ the values strictly exceed $.411,.49,.665196111,1$ respectively.
\end{enumerate}

Here are details of the branching behind this computation. Use inscribed polygons of $G$ with chord rows $31,32,33,36$ joining endpoint pairs $(0,3),(0,2),(3,7),(3,6)$ of faces in counterclockwise order. Their triples are $0ij$ with the two index sets respectively
$(\{1,2,3\},\{33,8\})$, $(\{32,3\},\{33,8\})$, $(\{31\},\{33,8\})$ and $(\{1,2,3\},\{36,11,7,8\})$. Every trial must have a ratio at least one. For $E(a,b)=(a^2-b^2,2ab)/(a^2+b^2)$ use angle grids $E(10^8a-xb,10^8b+xa)$ based on $(570,820),(980,197),(13,1000)$. The third trial follows the maximizing supports on 8 towards angle $\pi$. Classify visits as through $B$, strictly between $B,D'$, or from $D'$ onward. The first two tables exclude the middle class, initial early visits and transitions to a different last face. The closed maximizing sets must meet since the terminal support includes $A$. Shared first indices can be chosen by recombining tight faces. The double support lies between third grid point $-5786150$ and $\pi$. Its late label precedes its early label in circular order by prefix contiguity. The normals $.995n_6+.005(1+t)n_7$ between 6 and 7 therefore give late visits as well.

If case 1 fails, use the offending support on the corner triangle for $t=-.589$ or $4.4$. In coordinates $(u,v-u)$ the constraint is $(1+t)u+(v-u)\le\min(1,1+t)$. The first two trial windows have endpoint directions $E(a,b)$ given by
\[
\begin{array}{rr}
(575071791,818102949)&(564388160,825509543)\\
(981804402,189895012)&(978640544,205578906).
\end{array}
\]
The endpoint exclusions remove $018$ on the left, $038$ on the right and competing ratios involving 33 or $028$ at thresholds $1-.000085,1-.000129$ respectively, except $028$ in the first window. Half-window cosines exceed these thresholds, so support interpolation excludes interior competitors too. In the exception the west, zero, middle and far tables give case 3. Otherwise continuity forces simultaneous ratios. Joint subdivision restricts the three angles to case 2. The restricted four-vertex split of the east table is needed only for the stronger three-segment variant and is not used to discard the exception here.

For clarity we describe the analytic certificate for case 2. Parametrize $A,B,D'$ on faces $8,0,3$ by fractions $z_0,z_1,z_2$ from the end of 8 towards the end of 7, from the end of 8 towards the end of 0, and from the end of 2 towards the end of 3 respectively, and the fourth point by $(u,v)=(z_3,r)$. Use the three pairs above with assigned model points, in face order,
\[
 (ABD',AAD'),\quad(ACD',AAD'),\quad(D'BC,D'BA).
\]
Each assigned ratio is a projection of a two-vector on $(\cos\theta,\sin\theta)$. For pair vectors $a_k,b_k$ set $G_k=\det(a_k,b_k)-|a_k-b_k|$ and let $G_0$ be one minus the chain length. Solve $G=0$, $DG^T\lambda=e_4+t e_3$ on the branch through
$(.37824008,.76957588,.03405904,.11621712,.47924872)$ at zero. Put $m(t)=r+t z_3$. The perpendicular feet on the three joining lines give the reference unit directions. The interval continuation in \texttt{Tube.py} and \texttt{Continue.py} uses 281 parameter cells, bounding inverse error by $\nu=\|I-BP\|_\infty<1$ for a midpoint preconditioner and enclosing residual corrections by the geometric tail $\nu/(1-\nu)$. It verifies $m'=z_3$, $-.00056<m''<-.00049$ and the point bounds in \texttt{Values.py} and \texttt{Local.py}.

To see what is certified, let $d_k$ be twice the tangent of half the actual angular deviation from the reference at $t$, $D_k=1+d_k^2/4$. For the six rows let $A_{il}$ be the three pulled-back weighted normals divided by the triple denominator, and $R_i$ the angular derivative of the model ratio at reference. Then $A=A^*+d_k Z$ with $Z=(\partial_\theta A^*-d_k A^*/2)/D_k$. Let $X,Y$ sum respectively $A,Z$ by assigned group and project onto each group tangent $JN_j$ for primary normals $N_j=n_8,n_0,n_3,.995n_6+.005(1+t)n_7$ respectively. Let $Q$ duplicate each of three entries. Put
\[
 w^0_{2k-1,2k}=(\lambda_k/\lambda_0)(R_{2k},-R_{2k-1}),\quad
 X^TH=-Y^T\operatorname{diag}(w^0)Q,\quad w=w^0+Hd .
\]
Fix rows four and six of $H$ as in \texttt{Balance.py}. Differentiating $G_k$ at the unit foot gives the two derivative coefficients $R_{2k},-R_{2k-1}$. Thus stationarity gives tangential balance at zero deviation, and the equation for $H$ restores it exactly at actual angles. Define $p_j$ by adding $p_jN_j$ to the grouped forces to obtain the length gradient $(-E_1,E_1-E_2,E_2-E_3,E_3)$ for unit chain directions $E_i$.

The interval checks give $w_i>0$, $p_3>.7$ (zero-based), and
$\sum w_i(1-\widehat H_i)\ge .045|d|^2$ for projections on model points. Indeed $1-\widehat H_i=(d_k^2/2-R_i d_k)/D_k$ and the paired linear terms cancel. The remaining symmetric quadratic matrix has diagonal dominance margin $.09$ with the factor $1/2$ outside. Assign forces now to actual labels. The three group prefixes have forces $-E_i$, and the other 46 admissible interval sums have squared norms below $.99994$. Therefore projection on actual points is at most one by telescoping. Projection on the model is exactly one. Subtracting gives
\[
 \epsilon p_3(f(t)-m(t))\ge .045|d|^2+\sum_i w_i(H_i-1)\ge0 .
\]
This proves the needed minorant. The point evaluations give the five cuts, using monotonicity after $4.5274712446800732$. At $1.6474$ use the lower Taylor bound from $1.6$ with derivative at least $.11621711893797925-.00056(1.6)$. In cases 1 and 3 interpolate the listed bounds by concavity. To extend left of $-.589$ use $v\ge u$, which makes $f(t)/(1+t)$ nonincreasing. In case 1 the chord from $-.589$ to $4.4$ alone exceeds the three interior thresholds. This establishes universality of $D$.

\subsection{Eighteen simultaneous cuts}
Use the row scales and indices given by \texttt{Multi/Check.py}. Add row
$R_{36}=1.28R_6-.28R_{31}-(0,0,.0000445)$ and rows $R_c=(R_i+R_j)/2-(0,0,10^{-6}b)$ for $c=101,\ldots,117$. The triples $(i,j,b)$ in order are
\[
\begin{array}{rrrr}
(18,19,15)&(19,20,10)&(21,12,9)&(12,22,10)\\
(22,23,34)&(23,13,9)&(13,24,9)&(24,25,32)\\
(25,14,8)&(14,26,8)&(26,27,19)&(27,17,3)\\
(17,28,2)&(28,15,2)&(15,29,2)&(29,16,2)\\
(16,30,3)&&&
\end{array}
\]
Call this intersection $K$. Lower every new offset by $\eta=1.69\cdot10^{-12}$ to get $K^\sharp$. Define $T_c=D\cap\{n_c\cdot x\ge h_c-\eta\}$. Set $\rho=\tau=10^{-11}$, $\gamma=1-10^{-13}$, $o=(.8,.2)$, and use subscripts for homotheties about $o$.

\begin{thm}[Computer-assisted]
Both intersections are universal 49-gons, with
\[
 .24365393682186345967<|K^\sharp|<.24365393682186345968 .
\]
Every intermediate body between $K^\sharp$ and $D$ has the same critical paths of length at most one, with precisely the same critical placements and contact normals. Here critical means fitting but not fitting strictly.
\end{thm}
\begin{proof}
The following is the exclusion verified below. Suppose a path of length at most $1+\rho$ cannot fit strictly in $K_\gamma$. No placement in $D$ can meet a cap $T_c$ while touching a balanced triple $0,i,j$ at counterclockwise support ends $B,E,A$ with
\[
 a_0\det(B,n_0)+a_i\det(E,n_i)+a_j\det(A,n_j)\le\tau .
\]
All balanced triples of $D$ have $i=1,2,3$ and $j$ among the 28 faces following 3 before 0.

First suppose such a path fits strictly in $D$ but not strictly in $K$. Slide right to face 0. Other normals have nonpositive horizontal component. The copy reaches or crosses a cut, since otherwise one can back off slightly. On every removed part $h_0-n_0\cdot x>.53$, while $|n_0|<1$ and vertical width is below $.443$. Thus diameter exceeds $.53$ and some angle is impossible. At the left endpoint of a component of $F<1$ for $D$, the ratio is one with nonpositive right and hence left derivative. The exclusion implies that the unique placement avoids every closed cap. Strict placements approaching from the right converge to it by uniqueness, so some fit strictly in $K$, a contradiction. For a critical path in $D$ each successful placement has nonpositive left derivative as well, so all avoid the caps.

Write $m_D,m_K$ for the minimal scales. For length $\ell>0$ the preceding argument applied after rescaling gives $m_K\le\max(m_D,\ell/(1+\rho))$. Indeed if $m_D$ is smaller than this second number use strict containment at that scale, and otherwise the normalized path is critical for $D$ and preserves all its placements. Every new slack at $o$ exceeds $.17$, so $K_{1/(1+\rho)}\subset\operatorname{int}K^\sharp$. When $m_D<1$ but $m_D\ge\ell/(1+\rho)$, scale the cap-avoiding normalized copy back inside $K^\sharp$. This proves the result, including identity near each critical contact. Rational adjacent intersections and the shoelace formula give the area. Row 36 replaces face 6 entirely.

\begin{figure}[ht]
\centering\includegraphics[width=.88\linewidth]{cuts.pdf}
\caption{The polygon and the vertical gap between the old boundary and cut 36. The graph magnifies depth by a factor of one million.}
\end{figure}
For the exclusion, select a support $C$ in the cap. Except at $(i,j)=(3,8)$ the 17 small caps may use one enclosing cap with normal $(n_{101}+n_{117})/2$ and the smallest projection over their vertices. Enumerate the four labels $C,B,E,A$ in tour order, retaining first index larger than last by reversal and requiring circular adjacency of the first two. This gives eight orders. Fixed trials use inscribed test polygons and orthogonal maps represented by rational half angles with either hand. Failure requires at least one test triple ratio $\ge\gamma$. Branch over these triples, adding their support labels.

Continuous trials at $(3,8)$ use rotations through $2\arctan t$ followed or preceded by the sign and reflection choices in the checker. For transformed hull $Y$, translate to touch 0 and 3. With $u=xn_0+yn_3$ the excess on row $(u,h)$ is
\[
 h_Y(u)-xh_Y(n_0)-yh_Y(n_3)-\gamma(h-xh_0-yh_3).
\]
At the right parameter endpoint record nonnegative excess on 8 if possible. Otherwise use the left endpoint if negative there, or the rightmost zero. Some further face must then have nonnegative excess, since otherwise one can move slightly right at a zero and back away from both pinned faces. A ray from an interior point to an offending point exits on one of the boundary chains with endpoint pairs
$(3,20),(20,4),(4,26),(26,7),(0,2)$.
The respective chord has nonnegative excess. Bisection of a chain reselects a support and discards obsolete ordering conditions. This gives $1+5+5$ branches.

For cut 36 in order $A,B,E,C$ at $B_y\ge.25$ use $\max_{a=1,2,3}H_{0a8}-\gamma$ instead. After pinning 0 choose the most restrictive of the three upper translation bounds along it. At a negative value one can back down along 0 and then move inside if all remaining lower faces are strict. Continuity of the minimum of the three bounds gives the same conclusion from the right at a last zero. Only the first four chains are needed, hence $3(1+4+4)$ alternatives. The exact trial intervals and height splits are part of the root generator. Splits overlap at endpoints. The counts are $1061+664+17\cdot7+17(2\cdot121+11)+30=6175$. The last 30 are the net replacement of three double-zero branches for cut 101 by eleven trials each.

Each terminal record lists nonnegative integer multipliers. Translate $C$ to zero and minimize the resulting affine bound over the cap vertices. Round each force component down on the $10^{-17}$ grid before corner evaluation, deducting four grid units per nonreference label since the matrix norm is below two and distances at most $1+\rho$. The checker verifies positivity and the strict reverse of the telescoping inequality by squared integer comparisons. The compressed tree has 431514 leaves and 70322278 norm comparisons, with 2911 further order exclusions. The original depth $10^{-12}$ yields area in $(.24365393682204467536,.24365393682204467537)$. The additional $6.9\cdot10^{-13}$ of depth was verified by \texttt{Multi/Deeper.py}. It recomputes the enlarged closed caps, including the common enclosing cap, while leaving the test polygon $K$ and all multipliers unchanged. The complete tree passes again. The scaling margin is strict since $1.69\cdot10^{-12}<.17/(10^{11}+1)$. The independent root check reconstructs $D$, compares its vertices, checks the root order and tests interval enumeration against brute force on 552 small instances.
\end{proof}

\subsection{Robustness under a change of the outer body}
For the sensitivity estimate only, use the smaller depth $\eta=10^{-12}$. If $\ell\le1$, $m_D(X)\ge1-\sigma$ and $Q$ is a placement in $D_{1+\sigma}$, $\sigma=10^{-27}$, then every new support is strictly below $h_c-\eta/2$. To prove this rotate $Q$ about $o$ through $-r\le t\le0$, $r=10^{-15}$. Its translation-only ratio satisfies $1-\sigma\le F(t)\le1+\sigma+7r$, since $D\subset o+\B$, all normal lengths are below $1.1$ and slacks exceed $.17$. For an optimal translation $v_t$, on each active face $n_i\cdot v_t\ge-(2\sigma+7r)(h_i-n_i\cdot o)$. The weights exceed $1/3$ and the denominator is below one. Balance therefore bounds the absolute projections by $3(2\sigma+7r)$ and inversion gives $|v_t|\le20(2\sigma+7r)$. Returning to unit scale moves points by less than $180r$ overall.

If the assertion fails, every normalized placement reaches the same closed cap, has length at most $1/(1-\sigma)<1+\rho$, and needs scale at least $(1-\sigma)/(1+\sigma+7r)>\gamma$ even in $D$. By the exclusion, every active torque exceeds $\tau$. The derivative formula gives $F'_-(t)>(1-\sigma)\tau$. Integration of this Lipschitz function forces $F(0)-F(-r)>2\sigma$, impossible.

Consequently for any $K_{1-\sigma}\subseteq U\subseteq D_{1+\sigma}$ impose all eighteen cuts at extra depth $\eta/2$. Near-critical copies survive unchanged. If $m_D<1-\sigma$, the scaling argument in the preceding proof places the path strictly inside both constraints at once. Thus the same paths of length at most one fit, with the same critical placements. The area drops by more than $1.31315\cdot10^{-13}$ by bounding the new area by $(1+\sigma)^2$ times the area of the half-depth polygon and the original below by $(1-\sigma)^2|K|$.

Return to $\eta=1.69\cdot10^{-12}$. Even the deepest certified polygon admits further simultaneous cutting by some positive amount. Otherwise failed paths for depths decreasing to the certified depth have a uniformly convergent subsequence after normalization. Its limit must be critical since a strict placement would persist. Choose successful copies of the failing paths in $D$ and pass to a convergent subsequence. The limit copy avoids every closed cap, hence the preceding copies eventually pass the deeper cuts, a contradiction.

\section{Reproducibility and scope}
For the strengthened numerical bound the area check floors $10^{50}|K^\sharp|$ to
\[
 24365393682186345967359609844688492562103895048254.
\]
The full reproducibility package combines the scripts and data for this article with the earlier covering checks. The archival source edition includes the Python checks and selected data. The full package is required for the C++ enumeration and the legacy JavaScript checks. Run with assertions enabled. The lower enumeration regenerates branches from its input parameters, whereas the upper checker reads stored multipliers and checks the trees. Neither procedure is a formal proof in a proof assistant. The approximation results before Theorem~\ref{pentagon}'s four-path computation use numerical certificates only for their stated numerical starting values and examples. In particular the polygonal stability hypotheses for the unrestricted problem remain open. The exact four-test example shows why stability alone need not identify a universal minimizer.

\paragraph{Disclosure.} This article was generated with AI assistance throughout, including the mathematics, software, numerical checks and English exposition. The depositor reports no personal verification or understanding of this manuscript. The byline identifies the human contributor. The text is primarily AI-generated. This work is distributed under the Creative Commons Attribution 4.0 International license.

\end{document}